\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[letterpaper,textwidth=15.65cm,textheight=25.25cm,centering,headsep=17pt]{geometry}
\usepackage{microtype,xcolor,xurl}
\definecolor{ink}{HTML}{194B65}
\usepackage[unicode,colorlinks=true,allcolors=ink,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Extrema of maximal torsion times the spectral bottom on simply connected domains},pdfauthor={Yibo Peng, Haotian Tang, Zhihao Zheng}}
\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{remark}

\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\D}{\mathbb D}
\title{Extrema of maximal torsion times the spectral bottom on simply connected domains}
\author[Y. Peng]{Yibo Peng\textsuperscript{1}}
\author[H. Tang]{Haotian Tang\textsuperscript{1}}
\author[Z. Zheng]{Zhihao Zheng\textsuperscript{2}}
\makeatletter
\renewcommand{\@setauthors}{%
  \begingroup
    \centering\author@andify\authors
    \vskip 12pt
    {\normalsize\scshape\authors\par}
    \vskip 5pt
    {\footnotesize
     \textsuperscript{1}\,School of Mathematical Sciences, Beijing Normal University, Beijing, China\par
     \textsuperscript{2}\,School of Physics and Astronomy, Beijing Normal University, Beijing, China\par
     \vskip 6pt}
  \endgroup}
\makeatother

\date{}
\begin{document}
\begin{abstract}
Over the class of nonempty simply connected plane domains with positive Dirichlet spectral bottom, including unbounded domains, the product of the spectral bottom and the supremum of the torsion function attains both its infimum and its supremum. We establish the explicit lower bound \(54001/50000\), prove strict positivity of the optimized quadratic bending cost under smooth periodic perturbations of the infinite strip, and construct convergent two-sided finite-grid bounds for both extrema.
\end{abstract}
\maketitle
\section{Introduction}

For an open set $U\subset\R^2$, write
\[
 \lambda_U=\inf_{0\ne v\in C_c^\infty(U)}
 \frac{\int_U|\nabla v|^2}{\int_U v^2},\qquad
 w_U(x)=\mathbb E_x\tau_U,\qquad W_U=\|w_U\|_\infty .
\]
Here $(X_t)_{t\ge0}$ is planar Brownian motion with generator $\Delta$, and $\tau_U=\inf\{t>0:X_t\notin U\}$. On bounded smooth domains the stopped martingale formula identifies $w_U$ with the solution of $-\Delta w=1$ with zero Dirichlet data; on general open sets this equality holds by monotone exhaustion. Under dilation by a factor $r>0$, the spectral bottom scales as $r^{-2}$ and the torsion as $r^2$. The product $\lambda_U W_U$ is therefore scale invariant. The variational definition of $\lambda_U$ applies on bounded and unbounded domains, whether or not the infimum is attained in $L^2(U)$. Denote the open disk with center $x$ and radius $r$ by $B_r(x)$, and abbreviate $B_r(0)$ by $B_r$.

This product connects two different measures of a domain's Dirichlet geometry: the spectral bottom controls the long-time decay of the heat semigroup, whereas the maximal torsion measures the largest expected lifetime before exit. The lower inequality $\lambda_U W_U\ge 1$ follows from the positive torsion equation. Van den Berg \cite{vb2017} showed the bound $1$ to be sharp among bounded connected domains. Henrot, Lucardesi and Philippin \cite{hlp} studied the bounded-domain extremal problem, including approximation by perforated domains and attainment of the maximum in the convex class. Simple connectivity excludes those perforations. In the convex planar class the strip gives the lower benchmark $\pi^2/8$, originating in Payne's inequality \cite{payne,vb}.

Van den Berg and Bucur \cite[following~(20)--(21) and~(22)]{vb} established a strictly positive gap above $1$ in the simply connected planar class and asked whether the infimum and supremum are attained. This raises a compactness question beyond the bounded convex setting: normalization by the spectral bottom allows diameters to diverge and boundaries to approach slits. We establish attainment over the full simply connected class without an area constraint, together with an explicit quantitative gap, local strip stability and controlled finite approximations. Determining the exact extremal values and identifying the extremizing shapes are further questions.

\begin{theorem}\label{thm:exist}
Let $\mathcal C$ be the nonempty simply connected plane domains with $\lambda_U>0$. Put
\[
 I=\inf_{U\in\mathcal C}\lambda_U W_U,\qquad
 J=\sup_{U\in\mathcal C}\lambda_U W_U .
\]
Both extrema are attained. After normalizing $\lambda_U=1$, a minimizing domain can be chosen to support a bounded positive solution $-\Delta u=u$, $0<u\le 1$, $u(0)=1$, continuous with zero boundary values. A maximizing domain can be chosen with $w_U(0)=W_U$. Moreover
\[
                    \frac{54001}{50000}\le I\le \frac{\pi^2}{8}.
\]
\end{theorem}

The upper bound is the value for the strip $\R\times(-1,1)$, whose torsion is $(1-y^2)/2$ and whose spectral bottom is $\pi^2/4$ by one-dimensional Dirichlet separation and horizontal cutoffs. Section~\ref{sec:compact} proves attainment using compactness and boundary estimates; Section~\ref{sec:conformal} establishes the conformal exit comparison, and Section~\ref{sec:quant} derives the explicit lower bound. Theorem~\ref{thm:strip} analyzes smooth periodic perturbations of the infinite strip to second order, and Theorem~\ref{thm:pixels} gives convergent two-sided finite-grid approximations for both extrema.

\section{Compactness at the minimum and maximum}\label{sec:compact}

We begin with a harmonic-measure estimate for simply connected domains, whose conformal ingredient is Lemma~\ref{lem:moment}. Brownian motion starting at $x\in U$ hits $\partial B_r(x)$ by the time it exits $U$ with probability at most
\begin{equation}\label{eq:exit}
              \min\{1,2\sqrt{d(x,U^c)/r}\}.
\end{equation}
The component of $U\cap B_r(x)$ containing $x$ is simply connected. Its conformal radius $\rho$ at $x$ satisfies $\rho\le4d(x,U^c)$ by Koebe's quarter theorem. Rescaling to the unit disk, \eqref{eq:circle} with $b=\rho/r\le1$ bounds the exit probability on the circle by $(2/\pi)\arcsin\sqrt{\rho/r}\le\sqrt{\rho/r}$.

\begin{lemma}\label{lem:bounds}
For any open set with $\lambda_U=1$, $1\le W_U\le \sqrt{2\pi}+1<4$. For simply connected $U$ with $\lambda_U\ge1$,
\[
                     w_U(x)\le11\sqrt{d(x,U^c)}.
\]
\end{lemma}
\begin{proof}
Let $p_U$ denote the killed heat kernel. The $L^2$ spectral bound, the semigroup identity and the free heat kernel yield
\[
 \|p_U(t,x,\cdot)\|_2\le e^{-t/2}\|p_U(t/2,x,\cdot)\|_2
 \le \frac{e^{-t/2}}{\sqrt{4\pi t}}.
\]
Cauchy--Schwarz on $B_{2t}(x)$ gives $\sqrt t\,e^{-t/2}$; the free planar Gaussian density $(4\pi t)^{-1}e^{-|y-x|^2/(4t)}$ integrates to $e^{-t}$ outside that disk. Consequently
\begin{equation}\label{eq:survival}
 \mathbb P_x(\tau_U>t)\le\sqrt t\,e^{-t/2}+e^{-t}.
\end{equation}
Integration, using $\int_0^\infty \sqrt t\,e^{-t/2}\,dt=\sqrt{2\pi}$, proves the upper bound. If $W_U<\infty$, the interior equation and the ground-state identity give, for every compactly supported smooth $v$,
\[
 \int |\nabla v|^2=\int w_U^2|\nabla(v/w_U)|^2+\int v^2/w_U\ge W_U^{-1}\int v^2.
\]
This proves the other bound. To prove the boundary estimate for $\lambda_U\ge1$, let $\sigma$ be the earlier of exit and the first hit of the unit circle about $x$. The estimate \eqref{eq:survival} remains valid and makes $\sigma$ integrable. The event $|X_\sigma-x|\ge r$ entails a hit of $\partial B_r(x)$ by exit. By the stopped martingale $|X_t-x|^2-4t$, layer-cake integration and \eqref{eq:exit}, the expected stopping time is at most
\[
 \frac14\int_0^1 2r\,2\sqrt{d/r}\,dr=\frac23\sqrt d,
 \qquad d=d(x,U^c).
\]
The time thereafter is at most $2\sqrt d\,W_U$ by the strong Markov property. For $d\ge1$ use $W_U<4$. These estimates remain valid by exhaustion on arbitrary simply connected domains.
\end{proof}

\begin{proof}[Proof of the attainment statements]
A Riemann map and the images of concentric disks with radii increasing to one give an exhaustion by smooth bounded simply connected domains. The spectra decrease to the original bottom by compactly supported tests, and the torsions and their suprema increase by monotone convergence. Thus the two extremizing sequences can be taken smooth and bounded, scaled to $\lambda_{U_j}=1$.

For the minimum choose the positive first eigenfunctions $u_j$ with $\|u_j\|_\infty=1$, translating their maximum points to zero. Then $-\Delta u_j=u_j\le1$ implies $u_j\le w_j$ by the maximum principle. For the maximum instead translate a maximum point of $w_j$ to zero. In both cases $w_j(0)\ge1$, so Lemma~\ref{lem:bounds} gives $d(0,U_j^c)\ge1/121$.

The compact connected complements $K_j=U_j^c\cup\{\infty\}$ have a Hausdorff convergent subsequence in the Riemann sphere. The limit $K$ is compact, connected, contains infinity, and avoids zero. Let $D$ be the component of its complement containing zero. The complement of $D$ in the sphere is connected: each of the other complementary components has nonempty boundary in $K$, so adjoining its closure preserves connectedness. The planar criterion gives simple connectivity. Every compact subset of $D$ lies in all sufficiently large $U_j$, so any nonzero $\varphi\in C_c^\infty(D)$ is an admissible test there and has Rayleigh quotient at least $\lambda_{U_j}=1$. Therefore
\begin{equation}\label{eq:spectral-liminf}
                           \lambda_D\ge1.
\end{equation}
In particular, $D\ne\R^2$ and $D\in\mathcal C$.

Interior elliptic estimates and the uniform torsion bound yield smooth convergence on compact subsets of $D$, along a subsequence, to a bounded solution $w$ of $-\Delta w=1$. At each finite point of $\partial D$ there are complement points of $U_j$ converging to it. Taking limits in the boundary estimate gives $w=0$ continuously on $\partial D$. To identify $w=w_D$, stop the Brownian path on smooth relatively compact exhausting subdomains of $D$. The exit times $\tau_n$ increase to $\tau_D$, since every path segment before exit is compactly contained in $D$. The time $\tau_D$ is integrable by \eqref{eq:survival} and \eqref{eq:spectral-liminf}, so it is finite almost surely. By continuity $X_{\tau_n}\to X_{\tau_D}\in\partial D$ almost surely. The boundedness of $w$ and its continuous zero boundary values allow dominated convergence in the stopped identity $w(x)=\mathbb E_x\tau_n+\mathbb E_xw(X_{\tau_n})$, yielding $w=w_D$.

For the minimizing sequence also take the smooth interior limit $u$ of the $u_j$. It solves $-\Delta u=u$, with $0<u\le1$, $u(0)=1$ (positivity follows from the strong minimum principle), and vanishes continuously on $\partial D$ since $0<u\le w$. For a compactly supported Lipschitz function $\eta$,
\[
 \int_{U_j}|\nabla(\eta u_j)|^2=\int_{U_j}(\eta^2+|\nabla\eta|^2)u_j^2.
\]
Since $0<u_j\le1$, the right-hand side is bounded by $\int_{\R^2}(\eta^2+|\nabla\eta|^2)$ independently of $j$. Passing to the smooth limit on compact subsets and exhausting $D$ gives $\eta u\in H^1(D)$. By the continuous boundary values, $\eta(u-\delta)_+$ has compact support in $D$ and converges to $\eta u$ in $H^1(D)$ as $\delta\downarrow0$, by dominated convergence of the truncated values and gradients. Hence $\eta u\in H_0^1(D)$, even when $\partial D$ contains slits of zero area. Testing with $\eta^2u$ now gives
\[
 \int_D|\nabla(\eta u)|^2-\int_D\eta^2u^2=\int_Du^2|\nabla\eta|^2 .
\]
Use the radial cutoff $\eta_L$ equal to one for $|x|\le1$, to $\log(L/|x|)/\log L$ for $1<|x|<L$, and zero outside $B_L$. Since $0<u\le1$, the right-hand side is bounded by the full-plane energy $2\pi/\log L\to0$. The test mass is at least the fixed positive number $\int_{D\cap B_1}u^2$. Thus $\lambda_D\le1$ and equality holds in \eqref{eq:spectral-liminf}. Hence
\[
 I\le\lambda_D W_D=W_D\le\lim_j W_j=I.
\]
For the maximizing sequence the selected peak persists: $w_D(0)=J$. Hence $J\ge\lambda_DW_D\ge W_D\ge J$ by \eqref{eq:spectral-liminf}. This gives the maximum and the stated normalization.
\end{proof}

\section{A conformal exit comparison}\label{sec:conformal}

We record Baernstein's bounded-univalent star-function comparison \cite[p.~164]{baernstein}, with a direct argument for the radial boundary estimate needed here. Let $f:\D\to\D$ be univalent, $f(0)=0$, $|f'(0)|=b>0$. Set $K(z)=z/(1-z)^2$ and choose $0<a\le1$ by $b=4a^2/(1+a^2)^2$. The function $k=K^{-1}(bK)$ maps $\D$ onto the slit disk $\D\setminus[-1,-a^2]$ (with the limiting full disk for $a=1$). For $s<0$, $0\le\theta\le\pi$, define
\[
 Z_f(s,\theta)=\sup_{|E|=2\theta}\int_E\log|f(e^{s+it})|\,dt .
\]
\begin{proposition}[Bounded-univalent comparison]\label{prop:star}
The star functions satisfy $Z_f(s,\theta)\le Z_k(s,\theta)$ for $-\infty<s\le0$, where at $s=0$ the functions are defined by radial boundary values.
\end{proposition}
\begin{proof}

\emph{Step 1 (Subharmonicity).}
The function $u(s,t)=\log|f(e^{s+it})|$ is harmonic. If it is constant on some circle, the harmonic function $\log|f(z)/z|$ is constant inside that circle and hence everywhere, so $f$ is linear; its star function is harmonic. Otherwise, at $0<\theta<\pi$, the maximizing set consists of finitely many intervals $[a_j,b_j]$ cut out by a threshold of the real-analytic circle values. Merge intervals meeting at isolated threshold points. Their endpoints satisfy $u_t(s,a_j)\ge0$ and $u_t(s,b_j)\le0$. Write $\delta=\vartheta-\theta$. The function
\[
 g(\sigma,\vartheta)=\int_{a_1-\delta}^{b_1+\delta}u(\sigma,t)\,dt
       +\sum_{j=2}^m\int_{a_j}^{b_j}u(\sigma,t)\,dt
\]
is a smooth local lower support of $Z_f$. Harmonicity and endpoint differentiation give at contact
\[
 g_{ss}=\sum_{j=1}^m\bigl(u_t(s,a_j)-u_t(s,b_j)\bigr),\qquad
 g_{\theta\theta}=u_t(s,b_1)-u_t(s,a_1).
\]
Their sum is nonnegative.

\emph{Step 2 (Comparison function).}
For $k$, the maximizing interval is $(-\theta,\theta)$: from
\[
 (zk'(z)/k(z))^2=(1+4K(z))/(1+4bK(z))
\]
the quotient on the right has positive imaginary part in the upper half disk when $b<1$. The square-root branch from the positive real interval therefore gives $\partial_t\log|k|<0$ on $0<t<\pi$. For $b=1$, $k$ is the identity. Hence $Z_k$ is harmonic. The two star functions agree at $\theta=0,\pi$, by the logarithmic mean $s+\log b$, and their difference tends uniformly to zero as $s\to-\infty$.

\emph{Step 3 (Outer flux).} For $s_1<s_2<0$ the outer flux bound is
\begin{equation}\label{eq:flux}
 Z_f(s_2,\theta)-Z_f(s_1,\theta)\le2\pi(s_2-s_1).
\end{equation}
On compact substrips the star function is locally Lipschitz. At a nonconstant circle the maximizing sets converge in measure as $s$ varies, since the threshold level has measure zero; hence $\partial_s Z_f$ is the integral of $u_s$ over the maximizing set. By the Cauchy--Riemann equations $u_s\,dt=d\arg f(e^{s+it})$. Write $\Gamma_s=f(e^s\partial\D)$ for the positively oriented Jordan curve and $C_\tau=\{|w|=e^\tau\}$ for the threshold circle. Integrating the closed form $d\arg w$ over $\operatorname{int}(\Gamma_s)\cap\{|w|>e^\tau\}$ shows that the flux over the selected portion of $\Gamma_s$ equals the angular length of $C_\tau\cap\operatorname{int}(\Gamma_s)$, at most $2\pi$. Tangencies follow by approximating by transverse radii; the linear case is direct. Integrating in $s$ proves \eqref{eq:flux}.

\emph{Step 4 (Boundary comparison).}
Put $\theta_0=2\arcsin\sqrt b=4\arctan a$. At $s=0$ the first $2\theta_0$ of the boundary arc of $k$ maps to the unit circle, so $Z_k=0\ge Z_f$ when $\theta\le\theta_0$. When $\theta>\theta_0$, the omitted arcs are strictly within the slit preimage, where the map extends across the boundary and has constant boundary argument. Their angular flux tends to zero as $s\uparrow0$; the flux over the full circle is $2\pi$ by the logarithmic mean. Thus $\partial_s Z_k(0-,\theta)=2\pi$. Fatou's theorem supplies radial boundary values almost everywhere. The image $f(\{|z|<1/2\})$ contains a neighborhood of zero, so univalence bounds $|f|$ away from zero on $\{1/2\le |z|<1\}$ and $|f|\le1$. Dominated convergence of the logarithms in $L^1$ implies continuity of their star functions up to $s=0$.

If $Z_f-Z_k$ has a positive value, add $\varepsilon(s^2-s)$ on a sufficiently long rectangle $[-M,0]\times[0,\pi]$. With fixed $M$ and sufficiently small $\varepsilon$, neither the left edge nor the horizontal edges reach the positive maximum. An interior maximum contradicts the strictly positive Laplacian of the perturbed lower support. A right-edge maximum at $\theta\le\theta_0$ is impossible by the boundary values. For $\theta>\theta_0$ the outward difference quotient is at most $-\varepsilon$ in the limit by \eqref{eq:flux}, whereas a right-edge maximum requires a nonnegative quotient. This contradiction proves the comparison.
\end{proof}

\begin{lemma}\label{lem:moment}
Let $p_f$ be the harmonic measure at zero of the outer unit circle in $f(\D)$, and $M_f$ the expected squared exit radius. Then
\begin{align}
 p_f&\le P_a:=4\arctan(a)/\pi,\label{eq:circle}\\
 M_f&\le P_a+\frac{2a(1-a^2)}\pi
 \int_0^1\frac{(1-t^2)(a^2+t^2)}{(1+a^2t^2)^3}\,dt\\
 &\le P_a+\frac{2a(1-a^2)}\pi(2a^2/3+2/15).\label{eq:moment}
\end{align}
\end{lemma}
\begin{proof}
The exit distribution is the pushforward of normalized circle measure under the boundary map, by conformal invariance and exhaustion. The zero set of the boundary logarithm has arc length bounded by that of the slit domain by the comparison. For the second inequality, for any $q$ the integral of $(\log|f|-q)_+$ is the maximum of $Z_f(0,\theta)-2q\theta$. The equality of integral means and these positive-part bounds give the comparison for convex functions by piecewise linear approximation; use $e^{2u}$.

To compute the slit moment, rotate the slit to $[a^2,1)$, and apply $\xi=\sqrt{(a^2-z)/(1-a^2z)}$, followed by $\xi^{-1}-\xi$. The right half disk maps to the right half plane, with basepoint $1/a-a$. The unit circle maps to $[-2i,2i]$ on the imaginary axis. On the slit sides $\xi=\pm it$, $0<t<1$, and the sum of the half-plane Poisson densities is
\[
 \frac{2a(1-a^2)}\pi\frac{1-t^2}{(a^2+t^2)(1+a^2t^2)}\,dt.
\]
Since $|z|=(a^2+t^2)/(1+a^2t^2)$ there, this gives the integral in \eqref{eq:moment}; omission of its positive denominator factor yields the last bound by integration. The case $a=1$ is the full disk.
\end{proof}

In particular $P_a=(2/\pi)\arcsin\sqrt b$, which gives the circle estimate in Section~\ref{sec:compact}.

\section{A quantitative lower bound}\label{sec:quant}

Normalize a smooth bounded simply connected domain by $W_U=1$. At $x\in U$ choose the component of $U\cap B_R(x)$ containing $x$, with conformal radius $\rho$, and put $m=w_U(x)$ and $A_0=1+R^2/4$. The harmonic function $w_U(y)+|y-x|^2/4$ has values between zero and $A_0$. By the exit identity and Lemma~\ref{lem:moment}, and by the derivative of the Poisson extension of bounded data at zero, respectively,
\begin{equation}\label{eq:grad}
 m\le p_f+(R^2/4)M_f,\qquad
 |\nabla w_U(x)|\le\frac{2A_0}{\pi\rho}\sin(\pi m/A_0).
\end{equation}
For the derivative bound, let $g:\D\to U_x$ be a conformal map onto the component $U_x$ of $U\cap B_R(x)$ containing $x$, with $g(0)=x$ and $|g'(0)|=\rho$. The harmonic pullback $h(z)=w_U(g(z))+|g(z)-x|^2/4$ takes values in $[0,A_0]$, and $h(0)=m$, $|\nabla h(0)|=\rho|\nabla w_U(x)|$. After rotating the coordinates, the directional derivative at zero is $(2\pi)^{-1}\int_{-\pi}^{\pi}2\cos(t)h(e^{it})\,dt$. With boundary values in $[0,A_0]$ and mean $m$, this integral is maximized by assigning value $A_0$ on $|t|<\pi m/A_0$ and zero elsewhere. Indeed, subtracting the cosine of the threshold angle times the zero integral of the difference gives a nonnegative difference in the objectives. Integration yields $(2A_0/\pi)\sin(\pi m/A_0)$. Division by $\rho$ gives the second inequality in \eqref{eq:grad}. If $a_0\in(0,1)$ satisfies
\begin{equation}\label{eq:radius-test}
 m>\frac{4A_0}{\pi}\arctan a_0+
 \frac{R^2a_0(1-a_0^2)}{2\pi}(2a_0^2/3+2/15),
\end{equation}
then $\rho>4R a_0^2/(1+a_0^2)^2$. Indeed, the exact slit exit moment is monotone in $a$ by domain inclusion and the stopped squared-radius martingale. If $a\le a_0$, use the exact bounds at $a_0$ and then their upper estimates, contradicting \eqref{eq:radius-test}.

Write $F=1-w_U$, $G=|\nabla F|^2$ so that $\Delta F=1$. For $t,Y>0$ put
\[
 s(y)=t(y-1+e^{-y}),\quad H(s(y))=t(e^y+e^{-y}-2),\quad s_0=s(Y)<1.
\]
\begin{lemma}\label{lem:grad-prop}
With $F,G,H,s_0$ as above, if $G\le H(s_0)$ on $\{F=s_0\}$, then $G\le H(F)$ on $\{F\le s_0\}$.
\end{lemma}
\begin{proof}
To see this, maximize $G/H(F+\varepsilon)$ on this compact set. If the maximum $c>1$ occurs, it is interior with $G=cH(F+\varepsilon)>0$. At this point $\nabla(G-cH)=0$ gives $2D^2F\nabla F=cH'\nabla F$. Choose orthonormal coordinates with first vector $\nabla F/|\nabla F|$; then $F_{11}=cH'/2$, $F_{12}=0$, and $F_{22}=1-cH'/2$ by $\Delta F=1$. Differentiation of $H$ gives $H'=e^y+1>2$ and $HH''=(H'-1)(H'-2)$ at $F+\varepsilon$. Thus at the maximum of $G-cH(F+\varepsilon)$ its Laplacian is
\[
 c^2(H'^2-HH'')-3cH'+2=(c-1)(3cH'-2(c+1))>0,
\]
contrary to the maximum property. Let $\varepsilon\downarrow0$.
\end{proof}

\begin{lemma}\label{lem:barta}
In the setting of Lemma~\ref{lem:grad-prop}, assume its level-set hypothesis and suppose $\Lambda s_0<1$ and the solution of
$v''=-Lt e^{-y}v$, $v(0)=1,v'(0)=0$, satisfies
\begin{equation}\label{eq:barta-hyp}
       v(Y)+\frac{1-s_0}{t(1-e^{-Y})}v'(Y)>0.
\end{equation}
Then $\lambda_U\ge \Lambda$.
\end{lemma}
\begin{proof}
Before a putative first zero of $v$, integration gives $v\le1$ and $v(y)\ge1-Ls(y)>0$, hence there is no first zero on $[0,Y]$. Define $V(s(y))=v(y)$. Since $(s')^2=te^{-y}H$ and $s''=te^{-y}$, we have
\[
 -V'-HV''=LV,\qquad
 -V'(s(y))=\Lambda\frac{\int_0^y e^{-x}v(x)\,dx}{1-e^{-y}}\ge LV ,
\]
so $V''\ge0$. Extend $V$ by its tangent line for $s>s_0$. Condition \eqref{eq:barta-hyp} ensures positivity up to $1+\delta_0$ for some $\delta_0>0$. On that extension, $-V'(s)=-V'(s_0)\ge LV(s_0)\ge LV(s)$, since $V$ decreases. Fix $0<\delta<\delta_0$ and put $P=V(F+\delta)$, avoiding the singular endpoint $s=0$. The monotonicity of $H$ and Lemma~\ref{lem:grad-prop} give $-\Delta P=-V'-GV''\ge -V'-H(F+\delta)V''=LP$ where $F+\delta\le s_0$; on the affine part $-\Delta P=-V'\ge LP$. The $C^1$ junction and piecewise $C^2$ regularity give a positive weak supersolution. The ground-state identity, obtained by testing with $\psi^2/P$, gives the desired Rayleigh bound for arbitrary $\psi\in C_c^\infty(U)$.
\end{proof}

We take rational parameters
\[
 R=1,\quad a_0=23/100,\quad t=21/100,\quad Y=4,\quad
 \Lambda=54001/50000,\quad m=1-s_0,\quad A_0=5/4 .
\]
Four strict bounds suffice, in order:
\begin{align*}
m-\frac{4A_0}{\pi}\arctan a_0
 -\frac{a_0(1-a_0^2)}{2\pi}(2a_0^2/3+2/15)&>1/2000,\\
H(s_0)-\left(\frac{2A_0(1+a_0^2)^2}{4\pi a_0^2}
                   \sin(\pi m/A_0)\right)^2&>1/25,\\
1-Ls_0&>3/10,\\
v(Y)+\frac{1-s_0}{t(1-e^{-Y})}v'(Y)&>1/60000.
\end{align*}
Exact rational interval arithmetic verifies all four inequalities: enclose $\pi$ by Machin's formula with alternating arctangent sums, $e^{-Y}$ by the reciprocal of the positive series for $e^Y$ with geometric tail bound, and the sine by alternating sums after reducing to $[0,\pi/2]$. To enclose the last line define $A_0^*(y)=1$ and
\[
 A_{j+1}^*(y)=\int_0^y(y-r)e^{-r}A_j^*(r)\,dr .
\]
The functions $A_j^*$ are nonnegative and nondecreasing on $[0,Y]$. Therefore
\[
 A_{j+1}^*(y)\le A_1^*(y) A_j^*(y)\le A_1^*(Y)A_j^*(y).
\]
For $j\ge1$, differentiation and this bound at index $j-1$ give
\[
 (A_{j+1}^*)'(y)=\int_0^y e^{-r} A_j^*(r)\,dr
 \le A_1^*(Y)\int_0^y e^{-r} A_{j-1}^*(r)\,dr
 =A_1^*(Y)(A_j^*)'(y).
\]
Since $LtA_1^*(Y)=Ls_0<1$, the function and differentiated series converge absolutely and uniformly on $[0,Y]$, and alternate with decreasing term sizes. The odd sum through $j=7$ of $\sum(-Lt)^j A_j^*$ and its derivative are consequently lower bounds for $v,v'$. Each term is a finite sum of $(\tilde u_m+\tilde v_m y)e^{-my}$ with rational coefficients. For $m\ge1$, twice integrating $(u+vy)e^{-my}$ with zero constant and linear initial data gives $(C_m+D_m y)e^{-my}-C_m+(mC_m-D_m)y$, where $D_m=v/m^2$ and $C_m=(u+2mD_m)/m^2$. The integrand in each recurrence has $m\ge1$ due to the factor $e^{-y}$. Evaluating the recurrence with outward rounding proves the four inequalities. Therefore \eqref{eq:radius-test} and \eqref{eq:grad} give the required level-set bound and Lemma~\ref{lem:barta} gives $\lambda_U\ge54001/50000$. Rescaling and the exhaustion argument of Section~\ref{sec:compact} prove the lower bound of Theorem~\ref{thm:exist}.

\section{Periodic bending of a strip}

Fix a period $P_0>0$ and real smooth $P_0$-periodic functions $h,b,k,c$ representing the center and half-width perturbations. For small $\varepsilon>0$ take the unbounded region
\[
 \varepsilon h+\varepsilon^2k-(1+\varepsilon b+\varepsilon^2c)
      <y<\varepsilon h+\varepsilon^2k+(1+\varepsilon b+\varepsilon^2c).
\]
Use probability-normalized Fourier coefficients, frequencies $\xi_j=2\pi j/P_0$, and denote period averages by an overbar. Put $\ell=\pi^2/4$ and define multipliers
\[
 A(\xi)=\xi\coth\xi,\quad B(\xi)=\xi/\sinh\xi,\quad
 C(\xi)=(\cosh\xi)^{-1},\quad D(\xi)=F_0(\xi^2-\ell),
\]
where $F_0(z)=\sqrt z\coth\sqrt z$, with $\sqrt{-z}\cot\sqrt{-z}$ for negative $z$ and continuous endpoint values. At zero $A=B=C=1$, $D=0$. Define $\mathcal P=8\lambda W/\pi^2$.

\begin{theorem}\label{thm:strip}
If $b$ is nonconstant, then $\mathcal P=1+2\varepsilon(\max Cb-\bar b)+O(\varepsilon^2)$ with strictly positive linear coefficient. If $b$ is constant, set
\[
 \mathcal H=C(c+h^2/2-hAh)+(Bh)^2/2,\qquad
 \alpha(z)=(F_0(z)-1)^2/2+F_0(z-\ell)-z/2 .
\]
Then
\begin{equation}\label{eq:strip-exp}
 \mathcal P=1+2\varepsilon^2\left(
 \sum_{j\ne0}\alpha(\xi_j^2)|\widehat h_j|^2+
 \max\mathcal H-\overline{\mathcal H}\right)+O(\varepsilon^3),
\end{equation}
where $\alpha(z)\ge z^2/1000$ for $0\le z\le9$, and $\alpha(z)\ge1/25$ for $z\ge9$. Optimization over the second-order half-width correction $c$ removes the peak term but leaves strictly positive bending cost if $h$ is nonconstant.
\end{theorem}

\begin{proof}
\emph{Step 1 (Periodic reduction).} Identify the left and right sides of a period cell, imposing Dirichlet data only at its top and bottom. The positive first eigenfunction of this compact cylinder extends periodically; the positive-function Rayleigh identity gives a lower bound for the spectral bottom on the unbounded region, and horizontal cutoffs give the reverse bound with extra quotient $O(L^{-2})$. The periodic extension of the torsion equals the bounded Dirichlet torsion by the stopped uniqueness proof above.

\emph{Step 2 (Differentiability).} Pulling back by the affine vertical coordinate puts the problems on a fixed smooth cell with coefficients analytic in $\varepsilon$. The implicit-function theorem in H\"older spaces applies to the Poisson equation by invertibility, and to the normalized simple first eigenpair by invertibility on its orthogonal complement and projection onto the eigenfunction. Differentiating the pullback family in the interior and expanding along the moving boundary justify the physical-coordinate expansions below.

\emph{Step 3 (Variations and optimized width).} Write $w=w_0+\varepsilon w_1+\varepsilon^2 w_2+\cdots$, $w_0=(1-y^2)/2$. The corrections are harmonic with $w_1(x,\pm1)=b\pm h$. Separation of variables gives $w_1(x,0)=Cb$. The unperturbed profile has a unique nondegenerate maximum at $y=0$ with $w_0''(0)=-1$. Compactness in the periodic variable and the implicit-function theorem give a maximizing point at $y=O(\varepsilon)$ uniformly in $x$ and a fiber maximum $1/2+\varepsilon Cb(x)+O(\varepsilon^2)$. Thus the first variation of $W$ is $\max Cb$. The eigenfunction starts at $v_0=\cos(\pi y/2)$ with unit squared vertical integral; $v_1(x,\pm1)=(\pi/2)(b\pm h)$. Green's identity paired with $v_0$ gives $\lambda'(0)=-2\ell\bar b$. Thus the first asserted expansion follows, and $\max Cb>\bar b$ when $b$ is nonconstant because the multiplier $C$ has no zero symbol and preserves averages.

Assume $b$ constant. Odd harmonic extension gives $w_{1,y}(x,0)=Bh$, $w_{1,y}(x,\pm1)=Ah$. Expanding the moved boundary gives
\[
 w_2(x,\pm1)=c\pm k+\tfrac12(h\pm b)^2-(h\pm b)Ah .
\]
The local peak occurs at $y=\varepsilon Bh+O(\varepsilon^2)$, uniformly in $x$. Substitution and maximization show
$W=1/2+\varepsilon b+\varepsilon^2(b^2/2+\max\mathcal H)+O(\varepsilon^3)$.
Reflection about the centerline reverses $h,k$ and preserves eigenvalues, so there is no mixed term between the constant $b$ and $h$, or linear term in $k$. Constant scaling gives the coefficient $3\ell b^2$, and the first variation gives $-2\ell\bar c$. For the bending term alone, $v_1$ is the odd solution of $(-\Delta-\ell)v_1=0$ with boundary values $\pm(\pi/2)h$, hence $v_{1,y}(x,\pm1)=(\pi/2)Dh$. Because $v_0''(\pm1)=0$, the second boundary values of $v_2$ are $-(\pi/2)hDh$. Green's identity gives the coefficient $2\ell\overline{hDh}$. Multiply these expansions. The second-order sum of $\overline{\mathcal H}$ and $\overline{hDh}-\bar c$ has symbol $(1+B^2)/2-A+D=(A-1)^2/2+D-\xi^2/2$ by $B^2=A^2-\xi^2$, giving \eqref{eq:strip-exp} after separating the peak excess $\max\mathcal H-\overline{\mathcal H}$. Choose
\[
 c=hAh-h^2/2-\tfrac12 C^{-1}((Bh)^2)
\]
up to an arbitrary constant to make $\mathcal H$ constant. This is smooth: the coefficients of $Bh$ have decay $O_N(e^{-|\xi_j|}(1+|j|)^{-N})$ for every $N$. In their convolution, $|\xi_i|+|\xi_{j-i}|\ge|\xi_j|$ and convolution of rapidly decreasing sequences remains rapidly decreasing. Multiplication by $C^{-1}$ cancels at most the factor $e^{-|\xi_j|}$ and preserves rapid polynomial decay.

\emph{Step 4 (High frequencies).} For $r=\sqrt z\ge3$, use
\[
 \alpha(z)=1/2+D(r)-A(r)+B(r)^2/2
 \ge\frac12-\frac{\ell}{r+\sqrt{r^2-\ell}}-\frac{2r}{e^{2r}-1}
 >\frac12-\frac{2.468}{3+2.55}-\frac6{399}>\frac1{25}.
\]
\emph{Step 5 (Low and intermediate frequencies).} For $0\le z\le9$, logarithmic differentiation of the Euler product for $\sinh$ gives, with $d_j=\pi^2j^2$,
\[
 S(z)=\frac{F_0(z)-1}{z}=\sum_{j\ge1}\frac2{d_j+z},\quad
 H_0(z)=\frac{F_0(z-\ell)}{z}=
 \sum_{j\ge1}\frac{2d_j}{(d_j-\ell)(d_j-\ell+z)} .
\]
Both are Stieltjes-type integrals $\int(1+zx)^{-1}\,d\mu(x)$. For the first four moments $m_i$, the inequality
$2p-(1+zx)p^2\le(1+zx)^{-1}$ follows by completing the square for $p(x)=c_0+c_1x$. Integrating and maximizing the resulting concave quadratic over $(c_0,c_1)\in\R^2$ gives the bound
\[
 (m_0,m_1)
 \begin{pmatrix}m_0+zm_1&m_1+zm_2\\m_1+zm_2&m_2+zm_3\end{pmatrix}^{-1}
 (m_0,m_1)^T.
\]
The matrix is positive definite because the measures have at least two support points. From the Taylor identity $2zF_0'=F_0+z-F_0^2$, the moment quadruples for $S,H_0$ respectively are
\[
 (1/3,1/45,2/945,1/4725),\qquad
 (1/2,1/(8\ell),(2\ell-3)/(48\ell^2),(15-4\ell)/(384\ell^3)).
\]
Inserting them, with $q_*=9+36\ell-16\ell^2$, gives
\begin{align*}
 S&\ge(315+14z)/(945+105z+z^2),\\
 \frac{1/2-H_0}{z}&\le
 \frac{48\ell^2-108\ell+q_*z}
 {2(192\ell^3-432\ell^2+(252\ell-96\ell^2)z+q_*z^2)}
 \le \frac{2600+42z}{50800+7400z+83z^2}.
\end{align*}
Here the last comparison uses the rational enclosure $2.46740<\ell<2.46741$ coefficientwise. Call these final rational bounds $p_1/q_1$ and $a_1/b_1$. Then
\[
 \frac{\alpha(z)}{z^2}=\frac12 S^2-(1/2-H_0)/z
 \ge (p_1/q_1)^2/2-a_1/b_1\ge 1/1000 .
\]
Indeed after multiplication by the positive denominators the last assertion is $(500p_1^2-q_1^2)b_1-1000a_1q_1^2\ge0$. Under $z=9x$ its constant and linear coefficients are positive and its other coefficients negative; it is concave on $[0,1]$ with positive endpoint values $153084330000$ and $18527964057$. Continuity handles $z=0$. This proves the positivity claimed. Finally $\alpha(z)=(1/18-1/(8\ell))z^2+O(z^3)$ and $\alpha(z)\to1/2$ at infinity from the same formulas, so the two endpoint orders in the piecewise lower bound of Theorem~\ref{thm:strip} are optimal.
\end{proof}

\section{Finite approximation to the two extrema}\label{sec:pixels}

We conclude with explicit approximation inequalities. For $L>4$ and mesh $\delta>0$, let $N=\lceil L/\delta\rceil$. Consider the finite family of connected simply connected open interiors of nonempty unions of closed grid squares in $[-N\delta,N\delta]^2$. Let $i,j$ be the minimum and maximum of $\lambda W$ over this family. Define
\[
 e=11\sqrt{2\delta},\quad A_1=1+6/L^2,\quad
 b_L=\min\{16/L^2,(4+\sqrt{L/2})e^{-L/4}+e^{-L/2}\}.
\]
\begin{theorem}\label{thm:pixels}
If $e<1/A_1$, then
\[
 (1/A_1-e)i\le I\le i,\qquad j\le J\le(j+e)/(1-b_L).
\]
In particular $L=k$, $\delta=1/(2k^2)$ with integers $k\ge12$ gives convergent two-sided estimates of error $O(k^{-1})$. Each individual grid value admits arbitrarily accurate rational upper and lower bounds.
\end{theorem}
\begin{proof}
\emph{Step 1 (Localization).} For a minimizing domain normalized by $\lambda=1$, set $\chi(x)=(1-|x|^2/L^2)_+^\gamma$ and $\chi_y(x)=\chi(x-y)$, with $\gamma=6/5$. Integrating the product-rule expansion of $\int_U|\nabla(\chi_y v)|^2$ over $y$ eliminates the cross term because $\int_{\R^2}\chi\nabla\chi=0$. For a nonzero $v\in C_c^\infty(U)$ this gives
\begin{align*}
 \frac{\int_{\R^2}\int_U|\nabla(\chi_y v)|^2\,dx\,dy}
 {\int_{\R^2}\int_U\chi_y^2v^2\,dx\,dy}
 &=\frac{\int_U|\nabla v|^2}{\int_Uv^2}
   +\frac{\|\nabla\chi\|_2^2}{\|\chi\|_2^2}\\
 &=\frac{\int_U|\nabla v|^2}{\int_Uv^2}
   +\frac{2\gamma(2\gamma+1)}{(2\gamma-1)L^2}.
\end{align*}
The cutoff quotient is $204/(35L^2)<6/L^2$. Choosing the Rayleigh quotient of $v$ sufficiently close to $1$ gives a translated intersection and one of its components, translated into $B_L$, with $1\le\lambda\le A_1$ and $W\le I$. Indeed some translate has a quotient at most the averaged quotient, and its quotient is the mass-weighted mean of the component quotients. These are admissible Dirichlet tests: approximate $\chi$ by smooth cutoffs compactly supported in $B_L$, then restrict to each open component. Every such component is simply connected because the union of the two sphere complements is connected (both contain infinity), and adjoining the closures of the other components preserves connectedness.

For a maximizing domain instead place the torsion peak at zero and intersect with $B_L$, keeping its component at zero. Before hitting the boundary, the chance of reaching $\partial B_L$ is at most $4W/L^2\le16/L^2$ by the stopped squared displacement identity. Alternatively, it is at most $\mathbb P(\tau>L/2)$ plus the free probability of reaching radius $L$ by time $L/2$; the latter is bounded by $4e^{-L/4}$ via the four coordinate-direction exponential martingales. Use \eqref{eq:survival}. By the strong Markov property the localized torsion's value at zero is then at least $(1-b_L)J$, and its spectral bottom is at least one.

\emph{Step 2 (Pixel approximation).} For any such localized $U\subset B_L$, select every closed grid square contained in $U$, and write $D$ for the interior of their union. The complement of $D$ is the closed union of unselected squares, each meeting $U^c$; with infinity it is connected. Every nonempty component of $D$ is therefore simply connected. Every $x\in U\setminus D$ belongs to an unselected closed grid square; otherwise all squares incident to $x$ would be selected and a neighborhood of $x$ would lie in their union. Each unselected square meets $U^c$ and has diameter $\sqrt2\delta$, so $d(x,U^c)\le\sqrt2\delta$ also at grid edges and vertices. The boundary estimate and the strong Markov property at $\partial D$ give $0\le w_U-w_D\le 11\sqrt{\sqrt2\delta}\le e$, extending $w_D$ by zero (also when $D$ is empty). On the common ambient $L^2$ space extend the Dirichlet inverses $T_U,T_D$ by zero. Their difference has symmetric pointwise nonnegative kernel, with each row integral at most $e$. Schur's test gives $\|T_U-T_D\|_{L^2\to L^2}\le e$. The inverses are compact by the compact Sobolev embedding on a common bounding box. Combining domain monotonicity with Weyl's eigenvalue inequality for compact self-adjoint operators yields
\[
 0\le \lambda_{U,k}^{-1}-\lambda_{D,k}^{-1}\le e .
\]
For empty $D$, this formula uses $T_D=0$ and zero reciprocal eigenvalues.

On the minimizing side $e<1/A_1$ ensures $D\ne\varnothing$. Select the component of $D$ with smallest first eigenvalue, at most $(1/A_1-e)^{-1}$, and use $W_D\le I$. Since $L>4$ gives $b_L<1$, on the maximizing side select the component with largest torsion supremum, at least $(1-b_L)J-e$ unless the latter number is nonpositive (in which case the required bound already follows). Its bottom is at least one. The other two inequalities follow because the chosen finite family is a subset of $\mathcal C$. The stated mesh gives the error using $b_L\le16/k^2$.

\emph{Step 3 (Finite rational certificates).} To certify an individual grid domain $D$, let $p$ be a rational polynomial such that $|1+\Delta p|\le\eta<1$ on $\bar D$ and $|p|\le B_0$ on the boundary. The maximum principle gives
\[
 (p-B_0)/(1+\eta)\le w_D\le(p+B_0)/(1-\eta).
\]
If another rational polynomial $q$ is strictly positive on $\bar D$ and $-\Delta q-lq>0$, the ground-state identity proves $\lambda_D\ge l$. Upper spectral bounds use continuous piecewise bilinear grid test functions with zero boundary coefficients. Polynomial inequalities are verified by Bernstein coefficients on refined closed squares: substitute $x=x_0+hz$, expand binomially, and convert $z^j$ into degree-$m$ Bernstein coefficients $\binom ij/\binom mj$; use the tensor formula in two variables. Exact bilinear cell mass and stiffness matrices are $h^2 M\otimes M$ and $K\otimes M+M\otimes K$, with $M$ diagonal $1/3$, off-diagonal $1/6$, and $K$ diagonal $1$, off-diagonal $-1$.

\emph{Step 4 (Convergence of the certificates).}
For the outer neighborhoods $D_\epsilon=\{x:d(x,\bar D)<\epsilon\}$, the eigenvalues increase to $\lambda_D$. To see this, normalize first eigenfunctions in $L^2$ and extend by zero to a fixed box. Bounded Dirichlet energies yield a weak $H^1$ and strong $L^2$ limit that vanishes outside $\bar D$. To recover its Dirichlet trace, first truncate to bounded values in $H^1$, then cut off logarithmically around the finitely many grid vertices. For each fixed truncation, the cutoff cost tends to zero by the logarithmic energy estimate in Section~\ref{sec:compact}; the removed portions of the original gradient also tend to zero. Off the vertices the flat-boundary zero trace criterion applies, so the limit lies in $H_0^1(D)$. The reverse Rayleigh inequality follows by weak lower semicontinuity.

Each boundary point admits an exterior cone, including a vertex at which opposite grid corners touch. Brownian motion starting at such a point enters the exterior of $\bar D$ arbitrarily soon, by Gaussian scaling (a positive lower probability of reaching the cone at arbitrarily small times) and the Brownian zero-one law. Applying the strong Markov property at the first exit of $D$ gives convergence of the decreasing outer exit times to $\tau_D$. They are dominated by the exit time of a fixed ball. Thus the outer torsions converge pointwise on $\bar D$ and uniformly there by monotonicity, continuity and exterior-cone regularity. Each $w_{D_\epsilon}$ is smooth on a neighborhood of $\bar D$; after smooth extension, approximation in $C^2(\bar D)$ by rational polynomials gives arbitrarily tight torsion certificates.

For $l<\lambda_D$, choose a sufficiently small $\epsilon$ with $l<\lambda_{D_\epsilon}$ and use the solution of $(-\Delta-l)q=1$ in $D_\epsilon$ with zero Dirichlet data. Positivity follows by testing the negative part using the spectral inequality and then the strong maximum principle. Its positive minimum on $\bar D$ and its strict differential margin persist under rational polynomial approximation in $C^2(\bar D)$. The upper spectral bounds converge by piecewise bilinear interpolation on refined grids of compactly supported smooth tests.

Finally each strict polynomial inequality holds coefficientwise on sufficiently fine Bernstein subdivisions, because the coefficients of a fixed-degree polynomial converge uniformly to its local values. Enumerating the rational certificates over increasing Bernstein subdivision depths and polynomial degrees therefore terminates at any prescribed target accuracy.
\end{proof}

\section*{Declaration of AI assistance}
OpenAI's ChatGPT and Codex were used extensively in the mathematical exploration, development of proofs, computational checks, literature review, and preparation of this manuscript. The authors directed the research and selected the results presented in this work. The authors take full responsibility for the mathematical claims and the final manuscript.


\begin{thebibliography}{9}
\bibitem{baernstein} A. Baernstein II, Integral means, univalent functions and circular symmetrization, \emph{Acta Math.} \textbf{133} (1974), 139--169. \href{https://doi.org/10.1007/BF02392144}{doi:10.1007/BF02392144}.
\bibitem{hlp} A. Henrot, I. Lucardesi and G. Philippin, On two functionals involving the maximum of the torsion function, \emph{ESAIM Control Optim. Calc. Var.} \textbf{24} (2018), 1585--1604. \href{https://doi.org/10.1051/cocv/2017069}{doi:10.1051/cocv/2017069}.
\bibitem{payne} L. E. Payne, Bounds for solutions of a class of quasilinear elliptic boundary value problems in terms of the torsion function, \emph{Proc. Roy. Soc. Edinburgh Sect. A} \textbf{88} (1981), 251--265.
\bibitem{vb2017} M. van den Berg, Spectral bounds for the torsion function, \emph{Integral Equations Operator Theory} \textbf{88} (2017), 387--400. \href{https://doi.org/10.1007/s00020-017-2371-0}{doi:10.1007/s00020-017-2371-0}.
\bibitem{vb} M. van den Berg and D. Bucur, On the torsion function for simply connected, open sets in $\mathbb R^2$, \emph{Potential Anal.} \textbf{63} (2025), 413--429. \href{https://doi.org/10.1007/s11118-024-10176-y}{doi:10.1007/s11118-024-10176-y}; \href{https://arxiv.org/abs/2402.14448v2}{arXiv:2402.14448v2}.
\end{thebibliography}
\end{document}